\documentclass[11pt,a4paper,reqno]{amsart}
\ifdefined\pdftrailerid\pdftrailerid{[<9CB3EE3932CE6D8D95A1D30F907A1184><9CB3EE3932CE6D8D95A1D30F907A1184>]}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathtools,amssymb,amsthm}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor,xurl}
\usepackage[textwidth=158mm,textheight=234mm,headheight=14pt,headsep=16pt]{geometry}
\definecolor{ink}{HTML}{144866}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,pdfauthor={Ke Yu},pdftitle={A sharp gap above the cross polytope for universal optimality}]{hyperref}
\usepackage{bookmark}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}

\newcommand{\one}{\mathbf 1}
\newcommand{\T}{\mathsf T}
\newcommand{\op}{\mathrm{op}}

\newcommand{\eps}{\varepsilon}

\newcommand{\fn}[1]{\lVert#1\rVert_{\mathrm F}}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{\mbox{arXiv:#1}}}
\newcommand{\hex}[1]{\href{https://hexagonmath.org/#1}{\mbox{Hexagon:#1}}}

\DeclareMathOperator{\tr}{tr}

\allowdisplaybreaks[2]

\title[A sharp gap for universal optimality]{A sharp gap above the cross polytope for universal optimality}
\author{Ke Yu}
\thanks{Preprint, version 1.0. ORCID \href{https://orcid.org/0009-0005-8320-6534}{0009-0005-8320-6534}.}
\date{}
\begin{document}
\begin{abstract}
Let $X$ consist of $n>2d$ distinct points on the unit sphere in
$\mathbb R^d$, where $d\ge3$. If $X$ is universally optimal, then
$n\ge16d/5$, with equality exactly for the sixteen vertices of the
five-dimensional demicube up to isometry. As $d$ grows we obtain
the stronger bound $n\ge(1-o(1))d^{4/3}$. Classical generalized
quadrangles attain the leading constant along an infinite sequence
of dimensions. Both bounds require only that the same configuration
minimize Gaussian energy along two sequences of positive parameters,
one tending to zero and the other to infinity. We show that these
tests force a spherical $3$-design, even at sizes where one cannot
assume the existence of a comparison design. Mixed cubic moments
constrain points without antipodes. For antipodal configurations
we use a second variation that preserves closest inner products
to first order. The Petersen code shows why the large parameters
alone do not suffice. The asymptotic bound also holds for a common
minimizer of logarithmic energy and Riesz energies along an unbounded
sequence of positive exponents.
\end{abstract}
\maketitle
\section{Introduction}

For a set $X$ of $n$ distinct unit vectors in $\R^d$, consider
the energy
\[
          E_f(X)=\sum_{\substack{x,y\in X\\x\ne y}}
                         f(\|x-y\|^2).
\]
A configuration is \emph{universally optimal} if it minimizes
$E_f$ among all such sets for every completely monotonic
$f$ on $(0,4]$. This is the spherical convention of
Cohn and Kumar \cite{OddCK}. The derivatives satisfy
$(-1)^j f^{(j)}\ge0$ for all $j\ge0$, with one-sided derivatives
at $4$. We will need far fewer potentials. For $\alpha>0$ put
\[
  E_\alpha(X)=\sum_{x\ne y}\exp(\alpha x^\top y).
\]
Multiplication by $e^{-\alpha}$ converts this to the Gaussian
of squared distance with parameter $\alpha/2$. Consider the
following condition on a single configuration, for fixed $d,n$:
\begin{equation}\label{eq:G}\tag{G}
 \begin{gathered}
 X\text{ minimizes }E_\alpha\text{ for every parameter in two
 positive sequences,}\\
 \text{one tending to zero and the other to infinity.}
 \end{gathered}
\end{equation}
The sequences may depend on $X$. Universal optimality implies
\eqref{eq:G}, even if the defining tests are restricted to
functions completely monotonic on the full positive half-line.
Allowing the minimizing configuration to vary with the parameter
would give a different problem.

The simplex and the cross polytope are universally optimal.
Cohn and Kumar \cite[Proposition~1.4]{OddCK} excluded all sizes
strictly between $d+1$ and $2d$. Ballinger et al.\
\cite[p.~4]{Ballinger} highlighted the consequent bound $n\ge 2d+1$
for new optima. Beyond $2d$ we obtain a sharp linear gap.

\begin{theorem}\label{thm:gap}
Suppose $d\ge3$ and $X\subset S^{d-1}$ satisfies \eqref{eq:G}.
If $n=|X|>2d$, then $n\ge16d/5$. Equality holds if and only if $d=5$ and $X$ is congruent to
the sixteen vectors $(\epsilon_1,\ldots,\epsilon_5)/\sqrt5$
with $\epsilon_i\in\{-1,1\}$ and $\prod_i\epsilon_i=1$.
\end{theorem}

The endpoint is the known sharp configuration associated with
the Clebsch graph \cite[Table~1]{OddCK}. No assumption is made
on antipodal pairs. In particular the open interval
$2d<n<3d$ and the size $3d$ are excluded even for configurations
with just a few antipodal pairs or none.

\begin{proposition}\label{prop:circle}
In $\R^2$ the configurations satisfying \eqref{eq:G}, and hence
also the universal optima, of each size $n\ge 2$ are exactly
the regular $n$-gons up to isometry, with an antipodal pair
at $n=2$. In particular both the pentagon and the hexagon
occur in $4<n<32/5$.
\end{proposition}
\begin{proof}
The regular polygon has $\lfloor n/2\rfloor$ distinct distances
and is a spherical $(n-1)$-design by summing the characters
$e^{ik\theta}$ for $1\le k<n$. Hence it is sharp in the sense
of Cohn and Kumar \cite[Theorem~1.2]{OddCK}. Conversely, taking
$\alpha$-th roots in the large-parameter comparisons of
\eqref{eq:G} gives optimality of the largest inner product. Every consecutive angular gap must
then be at least $2\pi/n$. As the gaps sum to $2\pi$, all are
equal.
\end{proof}

Theorem~\ref{thm:uo-density} gives a different sharp result
when the dimension grows. Uniformly over sets satisfying \eqref{eq:G}
with $n>2d$ we have
\[
                 n\ge (1-o(1))d^{4/3}.
\]
The exponent and leading constant are attained asymptotically by
the classical generalized quadrangle family. We do not assert
existence at this scale in every dimension. Our last section proves the
same lower bound for joint minimizers of a fixed potential
and an unbounded sequence of Gaussian or Riesz energies.
This includes a configuration minimizing all Riesz energies
with positive exponent. We do not assert that such a
configuration necessarily satisfies \eqref{eq:G}.

\subsection{From two energy tests to three moments}
The main obstacle is to show that $X$ is a spherical $3$-design
before making any assumption about its distances. For $n\ge2d$
the proof of Theorem~\ref{thm:odduniversal} has three steps.

\emph{Large parameters.}
Stationarity separates the contributions at the different inner
products. The neighbors at each level sum to a multiple of their
center. When $n>2d$, the largest inner product is positive.
A second variation shows that at an endpoint of a closest pair
the corresponding neighbors span the tangent space after projection.
Together these facts force a zero centroid and a scalar frame
operator. They do not by themselves force the third moment to vanish.

\emph{Small parameters.}
Once the first two moments are fixed, the first coefficient still
open to comparison in the Gaussian expansion is proportional to
\[
                 \left\|\sum_{x\in X} x^{\otimes 3}\right\|^2 .
\]
A comparison list with the three design moments makes this
quantity zero. This argument also covers $n=2d$ by comparing
the first three coefficients successively with the cross polytope.
We give explicit lists in the range of Bajnok's existence theorem.
For the corresponding size and classification questions without
energy minimization, see Xie
\cite[Theorems~3 and~12 and Corollary~13]{NewXie}.

\emph{Sizes without a comparison design.}
For odd $2d<n<5d/2$ with $d\ge4$, we instead construct a
centered tight list using five points in four dimensions and
antipodal pairs. Its third moment need not vanish. Its squared
norm is $3\mu(5/2-\mu)$, where $\mu=n/d$.
The constraints from the large parameters force a strictly
larger value for a putative minimizer. This excludes the size
itself. Separate shell arguments treat seven and nine points
in dimension three and thirteen in dimension five.

\subsection{From moments to cardinality}
We turn the design
identities into a bound on individual inner products by testing
a projected frame operator and a polynomial of two variables.
For low density this excludes all points without an antipode,
apart from a rigid endpoint. The remaining antipodal case
requires a different argument. We use a variation of the energy
that separates antipodal pairs while leaving closest inner
products unchanged to first order. A dimension count and a trace
estimate show that some such variation decreases the energy
for all sufficiently large Gaussian parameters. For the asymptotic bound, an
antipodal pair would force a large contribution from the remaining
points to a single row of the second moment matrix. Comparing
with generalized quadrangles then excludes such a pair in the
range of sizes that needs to be ruled out. The sharper concentration
conclusion of Theorem~\ref{thm:uo-concentration} uses optimality
at every positive Gaussian parameter.

Section~\ref{sec:finite} gives a finite test for the gap, with
just two global comparisons and further stationarity tests.
In contrast, the unbounded sequence in \eqref{eq:G} by itself
does not give the conclusion. In Section~\ref{sec:cold} we prove
that the ten-point Petersen code in dimension four minimizes
every Gaussian of sufficiently large parameter. For the
Riesz family at the same size,  Cohn, G\'omez-Serrano, Kryvonos, Liehr and Taylor
\cite{PetersenEnergy} prove that the two minimizers at Riesz
exponent two are selected on opposite sides of that exponent.
Our results concern how early a universal optimum can occur,
uniformly in dimension. A different question asks about large
cardinalities for fixed $d$. For a finiteness result on that
question see the recent preprint of Ning \cite{OddNing}.

\section{The Gaussian tests and the first three moments}
\label{sec:odduniversal}

\begin{theorem}\label{thm:odduniversal}
Let $d\ge2$, $n\ge2d$ and suppose that $X\subset S^{d-1}$ satisfies
\eqref{eq:G}. Then $X$ is a spherical $3$-design.
No such $X$ exists for odd $n$ with $2d<n<5d/2$, or for
$(d,n)=(3,9),(5,13)$.
\end{theorem}

\begin{corollary}\label{cor:twodistanceuniversal}
For a spherical configuration with exactly two distances between
distinct points, universal optimality, \eqref{eq:G} and being a
spherical $3$-design are equivalent.
\end{corollary}

\subsection{The large-parameter condition}
In this subsection suppose that a fixed $X=\{x_1,\ldots,x_n\}$
minimizes $E_\alpha$ for a sequence $\alpha\to\infty$.
It minimizes the largest off-diagonal inner product $s$, by
taking $\alpha$-th roots. Write $t_{ij}=x_i^\top x_j$.
The configuration is \emph{balanced}, meaning
\begin{equation}\label{eq:oddbalance}
 \sum_{j\ne i:\ t_{ij}=t}x_j
     =t\,|\{j\ne i:t_{ij}=t\}|\,x_i
\end{equation}
for every $i$ and every level $t$. In fact the tangent derivative
at $x_i$ gives
$\sum_{j\ne i}e^{\alpha t_{ij}}(x_j-t_{ij}x_i)=0$.
Divide by the exponential at the highest level in the row and
pass to the limit. Remove this vanishing vector sum and repeat.

For a twice differentiable motion of the points, the contribution
of an ordered pair with varying product $t$ to the second
derivative, divided by $\alpha e^{\alpha s_0}$, is
\begin{equation}\label{eq:gaussian-hessian}
          e^{\alpha(t-s_0)}
          \big(t''+\alpha(t')^2\big)
\end{equation}
at the initial configuration. At a point whose largest product
$s_0$ is positive, the projections of its $s_0$-neighbors on its
tangent space must span that space. Otherwise move that point
alone along a unit-speed great circle in a missing direction.
Each incident product at $s_0$ changes to $s_0\cos u$ at time $u$.
In \eqref{eq:gaussian-hessian} these terms each give $-s_0$,
all other moving terms tend to zero, and the fixed terms vanish.
This contradicts local minimality. Since the projections sum
to zero by balance, there are at least $d$ such neighbors.

It follows already that for $n>2d$ the set is a spherical
$2$-design. Indeed $s>0$, since otherwise the Gram matrix $G$
would satisfy $n^2/d\le\tr G^2\le2n$ by $t^2\le-t$ for
$-1\le t\le0$ and $\one^\top G\one\ge0$. Balance implies that
the centroid is parallel to each point and that each point is
an eigenvector of $M=\sum_i x_ix_i^\top$. Thus the centroid
is zero. At an endpoint of a pair at $s$, this point and all
its neighbors at $s$ have the same eigenvalue by nonorthogonality.
They span $\R^d$ by the tangent argument, so $M=(n/d)I$.

The following variant of \cite[Proposition~1.4]{OddCK} uses a
comparison that moves with the Gaussian parameter.
\begin{lemma}\label{lem:gaussian-lower-gap}
If $d+1<n<2d$, no fixed configuration of $n$ unit vectors in
$\R^d$ minimizes the Gaussian energy along an unbounded sequence
of positive parameters.
\end{lemma}
\begin{proof}
Write $c=n-d\ge2$ and $h=2d-n\ge1$.
Choose an orthonormal basis $e_1,\ldots,e_c,f_1,\ldots,f_h$
and let $F=\sum_{j=1}^h f_j$. For $\alpha\to\infty$, set
$\varepsilon=\alpha^{-2/3}$ and use the $2c+h=n$ points
\[
 \pm\sqrt{1-h\varepsilon^2}\,e_i-\varepsilon F,\qquad
 \frac{f_j-\varepsilon F}{\|f_j-\varepsilon F\|}.
\]
Products across different signed pairs are $h\varepsilon^2$.
All other off-diagonal products are at most $-\varepsilon/2$
for sufficiently large $\alpha$. Indeed the numerator of a
mixed product is $-\varepsilon+h\varepsilon^2$ and that for
distinct normalized points is $-2\varepsilon+h\varepsilon^2$.
The ordered off-diagonal sum of $e^{\alpha t}$ therefore
tends to $4c(c-1)$.

A fixed minimizer along an unbounded sequence must have all
off-diagonal products nonpositive. Join pairs with strictly
negative product. The Gram matrix is block diagonal over the
connected components, and each block has nullity at most one.
Indeed, for a nonsingleton block $B$, the matrix $I-B$ is
irreducible and nonnegative, with largest eigenvalue at most
one. If $B$ is singular, simplicity of the Perron eigenvalue
gives the assertion. Thus there are at least $c$ singular
blocks, each of size at least two. Select two points from each
of $c$ such blocks. Already these points give $4c(c-1)$
ordered zero products across blocks. Since $n>2c$ and $c\ge2$,
each unselected point has a zero product with at least one
selected point. The fixed configuration therefore exceeds
the limiting comparison energy, a contradiction.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:twodistanceuniversal}
assuming Theorem~\ref{thm:odduniversal}]
A two-distance $3$-design is sharp, hence universally optimal
by \cite[Definition~1.1 and Theorem~1.2]{OddCK}. Universal
optimality implies \eqref{eq:G}. For $n\le d+1$ the regular
simplex uniquely minimizes each Gaussian, by strict convexity
and the centroid bound on the mean product, and has just one
distance. Lemma~\ref{lem:gaussian-lower-gap} rules out
$d+1<n<2d$. For the remaining sizes apply
Theorem~\ref{thm:odduniversal}.
\end{proof}

\subsection{The small-parameter comparison}
Put $\mu=n/d$ and
\[
  \Gamma_i=\sum_j t_{ij}^3,\qquad
  \Gamma=\sum_i\Gamma_i
   =\left\|\sum_i x_i^{\otimes3}\right\|^2.
\]
The three design conditions up to degree three are zero
centroid, $M=\mu I$ and $\Gamma=0$. Adding the constant
diagonal terms to the energy, we have at fixed $n,d$
\begin{equation}\label{eq:smallgauss}
 E_\alpha(X)+ne^\alpha
 =n^2+\alpha\left\|\sum_i x_i\right\|^2
  +\frac{\alpha^2}2\left(\frac{n^2}d+\fn{M-\mu I}^2\right)
  +\frac{\alpha^3}6\Gamma+O(\alpha^4).
\end{equation}

A list with repetitions is allowed for comparison by continuity
on the full product of spheres. Thus whenever a $3$-design list
is available at the same size and dimension, optimality along
$\alpha\downarrow0$ forces the three conditions successively.
For $n>2d$ we already have the first two conditions from
the large parameters. Consequently in that range \eqref{eq:G}
implies
\begin{equation}\label{eq:GammaY}
 \Gamma(X)\le\Gamma(Y)\qquad
 \text{for every centered tight list $Y$ of the same size.}
\end{equation}
The centering and tightness of the comparison list are important.

For clarity we supply the comparisons needed from the existence
range in Bajnok's theorem \cite[Theorem~7.1]{OddBajnok}.
A positive semidefinite matrix of integral trace $p$ and rank
at most $p$ is a sum of $p$ unit-vector outer products.
See also Xie \cite[Lemma~7]{NewXie}, after division by two.
We recall the short argument. First
pad its positive eigenvalues by zeros to length $p$. There is
an orthonormal basis in which the resulting operator has
all diagonal entries one. Choose a first unit vector with
Rayleigh quotient one and continue by induction on the orthogonal
compression, whose average eigenvalue is still one. Factoring
the matrix in this basis and embedding its range gives the
assertion.

For even $n\ge2d$ apply this observation to $\mu I/2$ and
take both signs of the resulting $n/2$ vectors. For odd
$n\ge5d/2$ start with a regular pentagon in a plane with
orthogonal projector $P$. Add $(n-5)/2$ pairs whose axes have
frame operator $(\mu I-(5/2)P)/2$. The odd moments through
degree three vanish. This works when $n\ge2d+5$ and also
for $(d,n)=(6,15)$, where the rank is four.
In dimension two use Proposition~\ref{prop:circle} and the
polygon moment calculation. For $(d,n)=(4,11)$ use the eleven
vectors
\[
 \frac1{\sqrt2}(\cos(2\theta),\sin(2\theta),
                \cos(3\theta),\sin(3\theta)),\qquad
 \theta=2\pi j/11,\quad 0\le j<11.
\]
The frequencies $\pm2,\pm3$ are distinct and nonzero modulo
eleven, and no three of them sum to zero, even with repetition.
Character orthogonality proves the three moment conditions.
This is the configuration classified by Xie
\cite[Theorem~28]{NewXie}. Multiplication of the parameter
by three modulo eleven takes the frequencies $1,3$ there to
$3,-2$, equivalent by a permutation and a reflection.

For the remainder of the proof of Theorem~\ref{thm:odduniversal}
we thus need to exclude odd $2d<n<5d/2$ and the two cases
$(3,9),(5,13)$. We first derive common restrictions for the odd interval
and $(5,13)$, postponing $(3,9)$ until
Section~\ref{sec:oddnine}.

\subsection{Restrictions on negative products}\label{sec:odddegrees}
In this subsection $n$ is odd and either $2d<n<5d/2$ or
$(d,n)=(5,13)$. Write $s$ for the largest inner product of
distinct points of $X$. For $d\ge5$ we have $s\le1/5$ for these sizes. In
dimension five take the sixteen sign vectors of even parity,
divided by $\sqrt5$. Their off-diagonal inner products are
$1/5,-3/5$. For $d=5q+r$, $q\ge1$ and $0\le r<5$, use
orthogonal copies of this code and the $2r$ signed coordinate
vectors in the remaining dimensions. This gives $16q+2r\ge5d/2$
points. This also suffices for $(5,13)$, since $16\ge13$.
Taking subsets preserves the upper bound on the inner products. For $d=3,4$ we need seven
and nine points, respectively. In dimension three take the north
pole and two regular triangles at heights $1/4,-2/3$, rotated
by $\pi/3$ relative to one another. The largest inner product
is at most $1/4$, since the cross terms are at most
$-1/6+5\sqrt3/24$. Add one orthogonal antipodal pair in
dimension four. In particular $s\le1/4$ throughout.

Delete all antipodal pairs, writing $Y$ for the remaining
$m$ points. They have centroid zero, $m$ is odd, and
\begin{equation}\label{eq:oddrows}
 \Gamma=\sum_{x_i\in Y}\Gamma_i,\qquad
 \Gamma_i=\sum_{j=1}^n t_{ij}^3,\qquad
 \sum_{j\ne i} t_{ij}^2=\mu-1 .
\end{equation}
The first identity follows from cancellation of the two rows
of each antipodal pair. We have $m\ge5$. Indeed $m=1$ is
impossible. If $m=3$, the three unit vectors form a regular
triangle in a plane $L$. No antipodal pair can have its axis
in $L$, as its contribution in that direction together with
the triangle is $2+3/2>\mu$. For any axis $z$ outside $L$,
balance implies that
$\sum_{y\in Y}(z^\top y)^2y$ is parallel to $z$, by including
the term at $z$ and cancelling all antipodal pairs. This sum
also lies in $L$, hence vanishes. The only dependence among the
triangle vertices is their zero sum, so the three absolute
inner products with $z$ are equal. Their signed sum vanishes,
forcing all three to be zero. All pairs are therefore orthogonal
to $L$, contradicting $M|_L=\mu I_L$.

Fix $0<a<1$ and form the graph of inner products $-a$ on $X$.
At any vertex $u$ of positive degree $q$ its neighbors sum to
$-qa u$ by \eqref{eq:oddbalance}. A vertex cannot have degree
one. If a vertex $x$ of degree two is adjacent to $u$ of
degree at least three, let $x'$ be the other neighbor of $x$
and $y\ne x$ another neighbor of $u$. Then
\[
 x'=-2a x-u,\qquad (x')^\top y=a(1-2x^\top y)\ge a(1-2s).
\]
When $a>1/2$, a triangle of edges is impossible by summing its
three vectors and squaring, so $x'\ne y$. Since $s\le1/4$,
the displayed lower bound exceeds $s$. Thus no such adjacency
is possible. A component entirely of degree two lies in a plane
by the same recurrence. It cannot have length three, and length
four would force the two opposite vertices to coincide by the
recurrence around the cycle. At length at least five the circle
has some inner product at least $\cos(2\pi/5)>1/4$. We conclude
that every nonisolated vertex has degree at least three whenever
$a>1/2$.

\subsection{The odd interval}
Assume $2<\mu<5/2$. We show that no inner product in
$(-1,-2/3)$ occurs. For such a value $-a$, the preceding degree
bound and $q a^2\le\mu-1<3/2$ give $q=3$ at every nonisolated
vertex. At a vertex $u$ the three neighbors have mutual inner
products
\[
                        t=(3a^2-1)/2>1/6.
\]
Indeed their sum is $-3au$, so taking its inner product with
each neighbor determines the three pairwise inner products.
A quadrangle is impossible, since the squared norm of the sum
of its four vertices would be
$4(1-2a+t)=2(3a-1)(a-1)<0$. Each nonisolated vertex therefore
has six distinct vertices at graph distance two, all at inner
product $t$ with it. This contradicts
\[
 \mu-1\ge3a^2+6t^2>3(2/3)^2+6(1/6)^2=3/2.
\]
For $d=3$ this leaves just $n=7$. In each row the highest
positive level has at least three points. For a shell at
$t>0$ the normalized tangent projections lie on a circle,
sum to zero and have mutual products at most $1/4$. Thus there
are at most four of them. Two or four such points have an
opposite pair. Indeed two unordered pairs of unit vectors in
a plane having the same nonzero sum coincide. Applying this
to one pair and the negatives of the two remaining vectors,
or taking a zero pair sum, gives the claim. Opposite projections
give a product $2t^2-1\in(-1,-7/8]$, which is impossible.
There cannot be two positive shells of size three since the
row must also contain a negative entry. The positive products
would therefore form a cubic graph of odd order.

Assume $d\ge4$, and set $v=\mu-1$, $\Delta=5/2-\mu$.
We claim that
\begin{equation}\label{eq:oddupper}
                         \Gamma\le3\mu\Delta .
\end{equation}
Identify the direct sum of two orthogonal real planes with
$\mathbb C^2$. Put $p=2\mu/5$, and start with five points
\[
 \left(\sqrt p\,e^{i\theta},\sqrt{1-p}\,e^{2i\theta}\right),
 \qquad\theta=2\pi j/5,\quad 0\le j<5 .
\]

Their sum vanishes, and their frame matrix $M_5$ acts by
$\mu,\Delta$ on the respective planes. Add $(n-5)/2\ge d-2$
pairs with frame operator $(\mu I-M_5)/2$ on the axes, possible
by its trace and rank. The third moment comes only from the
five points. Averaging over their five angles, the two cosine
cubes have mean zero, while $\cos^2\theta\cos(2\theta)$ and
$\cos\theta\cos^2(2\theta)$ both have mean $1/4$. The ordered
cube sum is thus $25\cdot3p(1-p)/4=3\mu\Delta$, proving
\eqref{eq:oddupper} by \eqref{eq:GammaY}.

We contradict this bound in three ranges.
\begin{itemize}
\item If $m\ge13$, then every unpaired row satisfies
$\Gamma_i\ge1-2v/3=2\Delta/3$.
Hence $\Gamma\ge26\Delta/3>3\mu\Delta$.
\item If $m=5$, every product within $Y$ is at least $-1/2$.
Indeed a smaller product would require three neighbors, all
in $Y$, leaving just one entry of at most $1/4$ to make
the off-diagonal sum $-1$. Each row within $Y$ has at least
two negative entries, of total absolute sum at most $1+2/4$.
The paired contributions to its cube sum cancel, so
$\Gamma_i\ge1-(1+2/4)/4=5/8$. Thus $\Gamma\ge25/8>3\ge
3\mu\Delta$.

\item Let $m=7,9,11$. No negative product $-a$ in an unpaired
row has $a>\sqrt v/2$. Otherwise $a>1/2$ and $qa^2\le v$,
so every nontrivial component of its graph is cubic and
contained in $Y$. As above, it has no triangles or quadrangles.
It has at least ten vertices by the two-step count and even
order by regularity, hence exactly ten. Then each two nonadjacent
vertices have precisely one common neighbor. The adjacency
matrix satisfies $A^2=2I-A+J$. But $-3a$ is an eigenvalue by
balance, as seen on any nonzero column of point coordinates.
Thus $a=2/3$, which the earlier square-sum argument rules out
also at equality, since $v<3/2$.

Consequently $\Gamma\ge7(1-v^{3/2}/2)>3\mu\Delta$. To see the
last inequality write $h=v-1\in[0,1/2]$. Convexity and the
endpoint values give $v^{3/2}\le1+1.68h$. The gap is at least
$1/2-1.38h+3h^2>0$.
\end{itemize}

\subsection{Thirteen points in dimension five}
Here $s\le1/5$ and each off-diagonal row has sum $-1$ and
square sum $8/5$. No point has an antipode since $1+11/25<8/5$.
Write $-a$ for the least product in a row. Summing
$t^2\le(1/5-a)t+a/5$ gives $a\ge9/17>1/2$.

Two distinct negative levels $-a,-b$ at a vertex satisfy
$ab\le s$, by taking the mean product between their shells
in \eqref{eq:oddbalance}. Thus only one level below $-1/2$
occurs per row, and its edges attain both row minima. Its
multiplicity $k$ is at least three. Since $ka-1\le(12-k)/5$,
it is at most four.

For $k=4$, Cauchy--Schwarz gives
$(4a-1)^2\le8(8/5-4a^2)$ and hence $a<3/5$.
For $k=3$, the other nine entries lie in $[-1/(5a),1/5]$.
Applying the chord bound for the square on this interval gives
\[
 \frac85\le3a^2+\left(\frac15-\frac1{5a}\right)(3a-1)
              +\frac9{25a}
   =3a^2+\frac{3a}5-\frac45+\frac{14}{25a}.
\]
The right side is increasing on $[9/17,1]$ and is less than
$8/5$ at $3/5$. Thus $k=3$ would force $a>3/5$. The entire
component would have degree three. As before, it has no
triangles or quadrangles, hence has at least ten vertices
and even order. This would leave a nonempty set of at most
three vertices of minimum degree three. Thus $k=4$ everywhere.

The remaining eight entries sum to $4a-1\ge19/17$, so at
least six are positive. A nonpositive shell among them would
have size two at a level $-b$ with $b\le(6/5-19/17)/2<1/20$,
giving mutual product $2b^2-1<-3/5$. Thus all eight are positive.
At least five are at the largest level. A shell of size two
at a positive level is again impossible by the same pair test.
One of size three at $t>0$ would have mutual products
$(3t^2-1)/2\in(-1/2,0)$, already excluded in every row.
Thus all eight coincide. Their value $t$ and $a$ are determined
uniquely by $8t=4a-1$ and $4a^2+8t^2=8/5$ in the given range.

The negative graph is now triangle-free and $4$-regular.
With $A$ its adjacency matrix, $G=(1-t)I+tJ-(t+a)A$ and
$G^2=(13/5)G$ show that $A^2$ is in the span of $I,J,A$.
All nonadjacent pairs therefore have the same number of common
neighbors. Counting two-step paths at one vertex gives
$4\cdot3/8=3/2$ for this integer, a contradiction.

\subsection{A self-contained exclusion of nine points in dimension three}
\label{sec:oddnine}
The argument is independent of Leech's classification
of equilibrium configurations \cite{OddLeech}. Suppose that $X$ satisfies \eqref{eq:G}. It is a balanced $2$-design and minimizes the largest inner
product $s$. We have $s\le1/3$ by taking three regular triangles at
heights $0,\pm\sqrt5/3$, with the two outer triangles aligned and
the middle triangle rotated by $\pi/3$. Each off-diagonal row of
the Gram matrix has sum $-1$ and square sum 2. No point can have
an antipode, since the other seven inner products with it would
then have absolute value at most $1/3$, giving a square sum
at most $1+7/9$.

We first show that every off-diagonal inner product is at least
$-\sqrt5/3$. Suppose $-a$ occurs with $a>\sqrt5/3$. The graph
of this inner product can have no nonzero degree $q$ other than
two. Indeed balance excludes degree one and gives
$q^2a^2\le q+q(q-1)/3$ by squaring the sum of the neighbors,
which excludes $q\ge3$. Each nontrivial component is a cycle
in a plane through the origin, since successive vertices satisfy
$x_{i+1}=-2a x_i-x_{i-1}$. There are at most five vertices by the
angular separation on the circle. Three are impossible since
$a>1/2$, and four would force opposite vertices to coincide by
the recurrence. The five vertices must form a regular pentagon,
since the recurrence gives a constant angular step on the circle.
For any remaining point the norm of its projection onto this plane
is at most $1/(3\cos(\pi/5))<1/2$, by choosing the closest angular
direction of the pentagon. Two such points on the same side of
the plane would have inner product greater than $3/4-1/4=1/2$.
Thus at most two points can remain, a contradiction.

Every row has a positive off-diagonal entry, since otherwise its
square sum is at most one. Consider a shell at a positive inner
product $t$. Its projections onto the tangent plane, normalized
to unit length, sum to zero and have pairwise inner products
at most
\[
                     (1/3-t^2)/(1-t^2)\le1/3.
\]
Thus the shell has between two and five points. Neither two nor
four is possible, since in each case there is a pair of opposite
projections. For four unit vectors in a plane with zero sum this
follows by pairing them into two pairs with opposite sums, since
a nonzero sum determines its unordered pair of unit summands.
The original pair would have inner product $2t^2-1\le-7/9$.

If the shell has five points, the remaining three entries of
the row are equal since no shell is a singleton. The row sum
and square sum give $5t^2+(1+5t)^2/3=2$, so $t=1/4$. But
then the normalized projections have largest inner product at
most $13/45<\cos(2\pi/5)$, impossible for five points on a
circle. Finally, two positive shells of size three at values
$t,t'$ would leave two equal entries $-b$. We would have
$t+t'=(2b-1)/3<1/6$, giving square sum at most
$3/36+10/9<2$. Thus every vertex has precisely three positive
inner products. The graph of positive inner products would be
$3$-regular on nine vertices, a contradiction.

This completes the proof of Theorem~\ref{thm:odduniversal}.
\hfill$\square$

\newpage
\section{Restrictions at points with no antipode}
\label{sec:unpaired}

\subsection{A projected frame identity}
\begin{lemma}\label{lem:projected}
Let $X$ be a spherical $3$-design, $\mu=n/d$, with all
off-diagonal inner products at most $s<1$. If distinct points
$y,z\in X$ have the same inner product $-a<0$ with $u\in X$, then
\[
      (a+s)(1-s)\le (a+s)(1-y^\top z)\le s\mu
\]
provided $s\ge0$.
\end{lemma}
\begin{proof}
For each vector $v$ perpendicular to $u$, the second and third
moments give
\begin{equation}\label{eq:tightprojected}
 \sum_{x\in X\setminus\{u\}}(s-u^\top x)(v^\top x)^2
                         =s\mu\,\|v\|^2 .
\end{equation}
All terms are nonnegative. Take $v=y-z$ and retain the two terms
at $y,z$.
\end{proof}

\subsection{A bound from the mixed cubic moments}
\label{sec:mixcubic}

\begin{lemma}\label{lem:mixcubic}
Let $X$ be a spherical $3$-design with $\mu=n/d$ and all
off-diagonal inner products at most $s\in(0,1)$. If $u^\top v=-a$ is the
least inner product in both corresponding rows, with $a\ge2s$,
then
\begin{equation}\label{eq:mixcubic}
                    a(1-a)\le s(\mu-2).
\end{equation}
\end{lemma}
\begin{proof}
For all $z,w\in[-a,s]$ we claim
\begin{equation}\label{eq:mixscalar}
 zw(z+w-2s)\le\frac{as}{a+s}(z-w)^2.
\end{equation}
This is immediate if $zw\ge0$. Otherwise write $z>0$ and
$w=-tz$ with $t>0$, interchanging the variables if necessary.
After division by $(z-w)^2$ the left side becomes
\[
               \frac{t(2s+(t-1)z)}{(1+t)^2}.
\]
For $t\le1$ this is at most $s/2$. For $1\le t\le a/s$ use
$z\le s$ to bound it by $st/(1+t)\le as/(a+s)$. Finally
for $t\ge a/s$ use $z\le a/t$, obtaining
$((2s+a)t-a)/(1+t)^2$. This is nonincreasing on this interval
since $a\ge2s$, and equals $as/(a+s)$ at its left endpoint. For $a>2s$, equality in
\eqref{eq:mixscalar} requires $(z,w)$ to be one of
$(0,0),(s,s),(-a,s),(s,-a)$.

For $x\in X\setminus\{u,v\}$ put $z=u^\top x$ and $w=v^\top x$.
Both variables lie in $[-a,s]$. The design equations, with the
two omitted contributions subtracted, give
\[
 \sum zw(z+w)=2a(1-a),\qquad
 \sum zw=-a(\mu-2),\qquad
 \sum(z-w)^2=2(1+a)(\mu-1-a).
\]
For the last identity use $\|u-v\|^2=2(1+a)$.
Sum \eqref{eq:mixscalar} and multiply by $(a+s)/(2a)$ to get
\[
 (a+s)(1-a+s(\mu-2))\le s(1+a)(\mu-1-a).
\]
Cancelling the positive factor $1-s$ after rearranging yields
\eqref{eq:mixcubic}.
\end{proof}

\subsection{Small integer competitors}
\label{sec:oddcompetitors}
We give explicit competitors showing that the least possible
largest inner product at size $\lfloor16d/5\rfloor$ is at most
$1/5$ for every $d\ge5$ except $d=6$, where it is less than
$201/1000$. For up to eighteen points in dimension six,
the five-dimensional configuration below together with one
orthogonal antipodal pair gives $1/5$.

The sixteen even sign vectors in dimension five, normalized to
the unit sphere, have largest inner product $1/5$. Taking an
orthogonal union with this code adds five dimensions and sixteen
points. Thus the bases $5,7,8,9,11$ cover every $d\ge5$ other
than six. For the last four bases take all cyclic shifts of the
three rows indicated for that dimension and add the indicated
extra rows, where $\mathbf1$ is the all-ones vector. Normalize
each vector separately.
\[
\begin{array}{c|r|l|c}
d& n&\text{Rows to be shifted}& \text{Extra rows}\\ \hline
7&22&(-77,-44,-25,-43,-12,-7,44)&\mathbf1\\
 &&(79,11,29,25,-20,-74,-18)&\\
 &&(62,28,-71,63,-22,36,-29)&\\[2pt]
8&26&(14,-8,-27,21,27,-26,10,-4)&
      (-27,5,-27,5,-27,5,-27,5)\\
 &&(-1,23,-4,-13,6,-38,-27,3)&
      (5,-27,5,-27,5,-27,5,-27)\\
 &&(19,5,-28,9,-4,15,4,38)&\\[2pt]
9&29&(4,6,-9,14,2,-13,10,-11,13)&\pm\mathbf1\\
 &&(7,2,1,17,-5,-14,-15,0,-10)&\\
 &&(-13,11,18,1,-4,0,-2,6,-15)&\\[2pt]
11&35&(-7,7,9,17,-13,3,-9,-1,-9,6,0)&\pm\mathbf1\\
 &&(12,-6,6,-4,2,-5,-8,12,-1,-19,-5)&\\
 &&(11,-6,-5,-10,-7,15,4,3,14,-5,4)&
\end{array}
\]
For nineteen points in dimension six take
\[
 \begin{gathered}
 (1,0,0,0,0,0),\quad (-24,-5,\pm20,0,0,0),\quad
 (8,27,\pm29,0,0,0),\\
 (-10,15,0,\pm36e_i)\quad(1\le i\le3),\\
 (13,-26,29\epsilon_1,29\epsilon_2,29\epsilon_3,29\epsilon_4)
 \quad(\epsilon_i=\pm1,\ \prod_i\epsilon_i=1),
 \end{gathered}
\]
where the $e_i$ are the coordinate vectors in $\mathbb R^3$.
Again normalize separately. For a threshold $A/B$, before
normalization the minimum over distinct rows $v,w$ of
\[
 A^2\|v\|^2\|w\|^2-B^2\max(v^\top w,0)^2
\]
is respectively $1047809,1588,187183,81,121$ for
$d=6,7,8,9,11$, using the fractions in lowest terms.
These checks use only integer dot products.

\subsection{The small dimensions}
\label{sec:universalsmall}
We show directly that in dimensions three and four a configuration satisfying \eqref{eq:G}
with largest inner product $s$ must be antipodal for $2d<n\le16d/5$. It suffices to consider
$n=8$ in dimension three and $n=10,11,12$ in dimension four,
by Theorem~\ref{thm:odduniversal}.

Suppose $u$ has no antipode, and write $-a$ for its least
inner product with another point. Then $a<1$ and
\[
 1=-\sum_{x\ne u}(u^\top x)^3
    \le a\sum_{x\ne u}(u^\top x)^2=a(\mu-1).
\]
In particular $a\ge1/2$, strictly since equality would force
four occurrences of $-1/2$ with the other entries zero, contrary
to the centroid condition. In dimension three we even have
$a\ge3/5$.

For eight points in dimension three use two squares at heights
$\pm\sqrt{2-\sqrt3}$, rotated by $\pi/4$ relative to one
another. This gives $s\le2-\sqrt3<27/100$. For twelve points
in dimension four use
\[
 2^{-1/2}(\cos(2\theta),\sin(2\theta),
         \cos(3\theta),\sin(3\theta)),\qquad
 \theta=2\pi j/12,\quad 0\le j<12 .
\]
The largest inner product is $1/4$, so also $s\le1/4$ for
the two smaller sizes.

In both dimensions $a^2>s$, so at each neighbor of $u$ with
inner product $-a$ this is again the least inner product.
Indeed, if another shell there had value $-b<-a$, the
mean inner product between the two shells would be $ab>s$
by balance. The graph of inner products $-a$ has nonzero
degrees at least three by the degree argument of
Section~\ref{sec:odduniversal}. In dimension three that
argument works because $a(1-2s)\ge(3/5)(1-54/100)>27/100$
and $s<\cos(2\pi/5)$. Squaring the sum of the neighbors of
$u$ now gives $a^2\le(1+2s)/3$.

In dimension three we obtain $a<18/25$ and
$a(1-a)>(18/25)(7/25)>(27/100)(2/3)$, contradicting
\eqref{eq:mixcubic}. In dimension four we have $a\le1/\sqrt2$,
so if $n\le11$ then $a(1-a)\ge1/\sqrt2-1/2>3/16\ge s(\mu-2)$,
another contradiction.

It remains to handle $(d,n)=(4,12)$. For the eleven inner
products $t$ with $u$ we have $\sum t=-1$, $\sum t^2=2$,
$\sum t^3=-1$. For every real $c$ this gives
\[
 0\le\sum (t+a)(t-c)^2
        =(11a-1)c^2-2(2-a)c+2a-1 .
\]
Hence $7a^2-3a-1\ge0$, so $a>129/200$. If at least four
entries equal $-a$, Cauchy--Schwarz on the remaining seven
would give $(4a-1)^2\le7(2-4a^2)$, impossible for
$a>129/200$. The same reasoning holds at every vertex of
the component of $u$, since $-a$ is the least inner product
at each such vertex. Thus this component has degree three.

The neighbors of any vertex have mutual inner product
$t=(3a^2-1)/2$, by balance. There is no quadrangle, since
the squared norm of its vertex sum would be
$4(1-2a+t)=2(3a-1)(a-1)<0$. Consequently there are six
distinct vertices at graph distance two from $u$, at inner
product $t$ with it. The last two entries in the row must
be equal. Indeed, the $-a$ shell is already full. If the entries
differ, at most one can equal $t$, leaving a singleton shell at
a point without an antipode.
Their value is $w=(3a-1-6t)/2$. Substitution into
$3a^2+6t^2+2w^2=2$ and $-3a^3+6t^3+2w^3=-1$ yields
\begin{align*}
 36a^4-18a^3-13a^2+4a+1&=0,\\
 216a^6-243a^5-54a^4+103a^3+9a^2-12a-3&=0.
\end{align*}
The two polynomials are coprime modulo five, with successive
remainders $a^3+2a-2,2a,-2$ upon starting with the sextic.
Neither leading coefficient vanishes modulo five. Thus they
have no common complex root, the final contradiction.

\subsection{The forced component at equality}

\begin{proposition}\label{prop:nopair}
Let $X$ be a balanced $3$-design of density $\mu=n/d$ having
a point without an antipode. Suppose its off-diagonal inner
products are at most $s$, where either
\[
 \text{(i)}\quad s=1/5,\quad \mu\le16/5,\qquad\text{or}\qquad
 \text{(ii)}\quad s=201/1000,\quad \mu\le19/6 .
\]
Then case (i) holds, $\mu=16/5$, and $X$ has a copy of the
five-dimensional demicube orthogonal to all remaining points.
\end{proposition}

\begin{proof}
Choose the least inner product $-a$ in all rows whose points
have no antipode. Then $1\le a(\mu-1)$ by the row cube sum,
so $a\ge5/11>2s$. Both ends of any such pair must lack
antipodes since $a>s$. Balance gives at least two neighbors
at $-a$. Lemmas~\ref{lem:projected} and~\ref{lem:mixcubic}
give
\[
 a\le \frac{s\mu}{1-s}-s\le\frac35,\qquad
                 a(1-a)\le s(\mu-2)\le\frac6{25}.
\]
Hence $a=3/5$, and equality throughout requires case (i)
with $\mu=16/5$.

Join the pairs with inner product $-a$ and take a connected
component $H$ containing an edge. At every edge equality
holds term by term in \eqref{eq:mixscalar}. It follows that
the Gram rows throughout $H$ have the same support, and that
all off-diagonal entries there are $-a$ or $s$. A point in
the support outside $H$ would have inner product $s$ with
every vertex of $H$, which is impossible. Indeed summing
\eqref{eq:oddbalance} for the shell at $-a$ shows that the sum of
the vertices of $H$ weighted by their degrees is zero.

Each row on $H$ has five entries $-3/5$ and ten entries $1/5$
by the first two moments. Thus $|H|=16$, and its span has
dimension $16/\mu=5$ by orthogonality to the other components
and tightness. Fix a vertex $u$. Its five neighbors form a basis
with mutual inner products $1/5$ (a triangle at $-3/5$
would have a vertex sum of negative squared norm) and sum $-3u$. Each remaining
point of $H$ has exactly two negative products with this basis,
as its inner product with $-3u$ is $-3/5$. The ten two-subsets
are therefore used once each, uniquely determining the points.
The even signs in dimension five realize this description.
\end{proof}

\section{The closest pairs in an antipodal configuration}
\label{sec:evenuniversal}

In this section suppose that $X$ satisfies \eqref{eq:G}, with
$d\ge3$ and $2d<n\le16d/5$. By Theorem~\ref{thm:odduniversal}
it is a balanced $3$-design. Let $s$ denote its actual largest
inner product between distinct points. Then $0<s<1$ since
$\mu-1>1$ and each off-diagonal row sums to $-1$.

By the one-point argument following \eqref{eq:gaussian-hessian},
at each point incident with a product $s$ the tangent
projections of its neighbors at $s$ span the tangent space.
There are at least $d$ such neighbors.

If there is an unpaired point, Sections~\ref{sec:oddcompetitors}
and~\ref{sec:universalsmall} and Proposition~\ref{prop:nopair}
give a demicube orthogonal to the rest. Its pairs at $1/5$
are closest pairs, so the spanning condition gives $d=5$
and proves the equality assertion. Conversely the demicube is
a two-distance $3$-design by sign symmetry in up to three
coordinates, hence universally optimal.

\subsection{Coupled velocities}

It remains to exclude antipodal sets. Write $n=2m$ with
$m=d+r$, $1\le r\le3d/5$. For the rest of this section use
$X$ for the matrix of representatives of the $m$ axes.
Choose unit representatives $x_i$ and put
$X=(x_1,\ldots,x_m)$. Thus $XX^\top=(m/d)I$. Let
$s=\max_{i\ne h}|x_i^\top x_h|$. Squaring and summing one
row of the Gram matrix yields
\begin{equation}\label{eq:motionwelch}
 (m-1)s^2\ge r/d,\qquad
 ds\ge \sqrt{rd/(m-1)}>\sqrt{5r/8}.
\end{equation}
Here $0<s<1$. On the axes join $i,h$ precisely when
$|x_i^\top x_h|=s$. Let $L$ be the set of nonisolated vertices,
$l=|L|$, $C$ the adjacency matrix on $L$, $e$ the number of
edges and $k_i$ the degrees on $L$. For each edge put
$\sigma_{ih}=\operatorname{sgn}(x_i^\top x_h)$.

By the spanning condition above, $k_i\ge d$ on $L$, so
$l\ge d+1$. Let $B=J-I-C$ be the complementary adjacency
matrix on $L$. Write
\[
 c_i=l-1-k_i,\quad w=l-1-d,\quad
 \bar c=l^{-1}\sum_{i\in L}c_i,\quad o=m-l,\quad z=\bar c+o .
\]
Thus $c_i\le w$, and $0\le z=m-1-2e/l\le r-1$.

For each $i\in L$ give both $x_i$ and $-x_i$ the same tangent
velocity $u_i$, keeping the other points fixed. Use the curves
\[
  t\longmapsto
  \frac{\pm x_i+t u_i}{\sqrt{1+t^2\|u_i\|^2}}.
\]
Write $U$ for the $d$ by $l$ matrix of velocities. 
We seek a matrix $T=X^\top U$. Begin with a formal $m$ by $l$
array $T$ and impose only
\[
         T_{ii}=0,\qquad T_{ih}=-\sigma_{ih}T_{hi}
                                \quad(ih\text{ an edge}).
\]
All other entries, including all rows outside $L$, are free.
These matrices form a Euclidean space for the Frobenius
inner product, of dimension
\[
                    D=l(m-1)-e=\tfrac l2(m-1+z).
\]
For an admissible motion each column must lie in the image
of $X^\top$, at a cost of at most $lr$ linear constraints.
The velocities are then uniquely determined and tangent.
Require in addition $U\one=0$, costing at most $d$ further
constraints and implying $T\one=0$. Let $V$ be the resulting
subspace, of actual codimension
\[
                       R\le lr+d<l(r+1).
\]

On a contact between $x_i$ and $\sigma_{ih}x_h$ the first
derivative of the inner product is
$T_{ih}+\sigma_{ih}T_{hi}=0$. The opposite contact has the
same property. For both, the second derivative is
\[
       2u_i^\top u_h-s(\|u_i\|^2+\|u_h\|^2).
\]
Apply \eqref{eq:gaussian-hessian} with $s_0=s$ along the
unbounded sequence. The velocities are fixed independently
of $\alpha$. Every noncontact term tends to zero, including
those from pairs that were antipodal. The contacts have zero
first derivative by construction. Summing over the two contacts
per edge and cancelling the common multiplicity, local minimality
requires
\[
 \operatorname{tr}(U C U^\top)\ge
 s\sum_{i\in L} k_i\|u_i\|^2\ge sd\|U\|_F^2.
\]
Tightness multiplies both the left and the far right by $m/d$
upon replacing $U$ by $T$.

Hence for $T\in V$,
\begin{equation}\label{eq:motionlower}
 \tr(T C T^\top)\ge sd\fn T^2,\qquad
 \tr(T M T^\top)\ge(2/3+sd)\fn T^2,\qquad
 M=(J-I)/3-B .
\end{equation}

\subsection{Small parameters}
For $d-r\ge3$ we have
\[
                   D-R>\tfrac l2(d-r-3+z)\ge0.
\]
When $r\le3$ this suffices. Indeed the first trace in
\eqref{eq:motionlower} is at most $(r-2)\fn T^2$, since
$\|B\|_{\op}\le r-1$ and $T\one=0$. But $sd>\sqrt{5r/8}>r-2$,
a contradiction for nonzero $T\in V$.

The cases
\[
 (d,r)=(3,1),(4,2),(5,3),(7,4),(8,4),(9,5)
\]
are impossible by \eqref{eq:motionwelch}. Indeed the upper
bounds for $s$ from Sections~\ref{sec:oddcompetitors}
and~\ref{sec:universalsmall} are respectively
$.27,.25,.2,.2,.2,.2$. For $(d,r)=(10,6)$ the upper
bound $1/5$ forces equality in the row square estimate,
so every pair of axes is adjacent. Then $B=0$ contradicts
\eqref{eq:motionlower} as $D>R$. The cases left have
$r\ge4$, $d-r\ge4$.

\subsection{Compressing a trace-zero form}
Let $K$ be the symmetric matrix of $T\mapsto\tr(T M T^\top)$
on the original $D$-dimensional space. Use one unit coordinate
for each free cell and one for each edge. The latter has two
entries of absolute value $1/\sqrt2$ in different rows, with
relative sign prescribed by the edge. Thus $\tr K=0$ since
$M$ has zero diagonal. For the orthogonal projector $P$ onto
$V$ the second inequality in \eqref{eq:motionlower} requires
\begin{equation}\label{eq:trproject}
 \frac23+sd\le \frac{\tr(PK)}{D-R}
 =\frac{\tr((P-(D-R)I/D)K)}{D-R}
 \le\sqrt{\frac{\fn K^2 R}{D(D-R)}} .
\end{equation}

Write $h_{ij}$ for the squared weight of cell $(i,j)$ in
its basis vector. This is zero on the diagonal,
$(1+B_{ij})/2$ for $i\in L\setminus\{j\}$, and one outside
the active rows. Any two distinct basis vectors share at most
one row. Therefore with $F(A)=\sum_{i,j,k}h_{ij}h_{ik} A_{jk}$
we have the exact identity
\[
 \fn K^2=\sum_{i,j,k}h_{ij}h_{ik} M_{jk}^2
        =\frac{F(J-I)}9+\frac{F(B)}3 .
\]
Here $i$ ranges over all $m$ rows, and $j,k$ over $L$.
For $F(B)$, expand $(1+B_{ij})(1+B_{ik})$ off the
diagonal in active rows. The constant term summed against
$B_{jk}$ contributes $(l-2)l\bar c$. Each linear term
contributes $\sum_i c_i(c_i-1)\le l\bar c w$ and the product
term is no larger. Including the other $o$ rows gives
\[
 \frac{4F(B)}l\le (4o+l-2+3w)\bar c\le(4m-3d-5)z .
\]

Similarly, using $c_i^2\le wc_i$,
\begin{align*}
 \frac{4F(J-I)}l
 &=4o(l-1)+l^{-1}\sum_{i\in L}
      \big[(l-1+c_i)^2-(l-1+3c_i)\big]\\
 &\le (4m-3l-2)(l-1)+(3l-d-6)\bar c\\
 &=(m-1)(m-2)+(3m-d-6)z+o(5-r-3z)\\
 &\le (m-1)(m-2)+(3m-d-6)z .
\end{align*}
In the last line $o>0$ implies $z\ge1$. Substituting into
\eqref{eq:trproject} yields
\begin{equation}\label{eq:motupper}
 (2/3+sd)^2<
 \frac{(r+1)[(m-1)(m-2)+(5d+15r-21)z]}
 {9(m-1+z)(d-r-3+z)} .
\end{equation}

\subsection{The scalar contradiction}
For $b<(2/3+\sqrt{5r/8})^2$ put
\[
 Q=9b(m-1+z)(d-r-3+z)
   -(r+1)[(m-1)(m-2)+(5d+15r-21)z].
\]
By \eqref{eq:motionwelch} and \eqref{eq:motupper}, $Q<0$.
We give choices of $b$ making $Q\ge0$. For $4\le r\le8$
use the following table. The stated lower bounds $d_0$
follow from $d\ge5r/3$ and the cases settled above.

\[
\begin{array}{c|rrrrr}
r&4&5&6&7&8\\ \hline
d_0&9&10&11&12&14\\
b&5&59/10&67/10&38/5&42/5
\end{array}
\]
For each column, substituting $m=d+r$ gives nonnegative
coefficients in $d-d_0$ and $z$. For $r\ge9$ take
$b=5r/8+3$ and $v=d-5r/3$. The coefficients of
$Q-Q|_{v=0}$ in $r-9,v,z$ are nonnegative. At $v=0$
the leading coefficient in $z$ is positive and the
\emph{negative} of the discriminant equals
\[
 \frac{r+1}{144}
  (6335r^3+125063r^2-1533312r+138672)>0 ,
\]
as seen by expanding in $r-9$. This proves the contradiction
and completes Theorem~\ref{thm:gap}. \hfill$\square$

\section{A finite number of Gaussian tests}\label{sec:finite}

The gap can be detected by finitely many stationary equations
and two global minimizations. We give no effective universal
threshold for the two parameters.
\begin{proposition}\label{prop:gauss-finite}
For fixed $d\ge3$ and $2d<n\le16d/5$, there exist
$0<a<b$ with the following property. Suppose a single configuration
globally minimizes the Gaussian energy at a positive parameter
below $a$ and at another above $b$, and is stationary at
$n-d-1$ further positive parameters, all $n-d+1$ parameters
being distinct. Then it is the five-dimensional demicube up to
isometry.
\end{proposition}
\begin{proof}
A local minimizer of even one Gaussian spans $\R^d$ if $n>d+1$.
Otherwise write $Z$ for its matrix of columns and let $C$ have
entries $e^{\alpha t_{ij}}$ off the diagonal and
$-\sum_{j\ne i} t_{ij}e^{\alpha t_{ij}}$ on the diagonal.
Then $ZC=0$ by stationarity. Give the points arbitrary scalar
velocities along a common unit normal to their span and use
great circles. All products have zero first derivative. The
second variation is $2\alpha$ times the quadratic form of $C$
on the velocity coefficients, so $C\succeq0$. For any correlation
matrix $H$ of any rank, convexity bounds the energy difference
from below by $\alpha\tr(C(H-Z^\top Z))=\alpha\tr(CH)\ge0$.
The unique minimizer among all correlation matrices is the
regular simplex Gram matrix by Jensen's inequality and the
centroid bound. Its rank is $n-1>d$, a contradiction.

At a fixed vertex the tangent projections of the other points
span dimension $d-1$, so their matrix has kernel of dimension
$n-d$. For each tested parameter $\alpha$ the vector
$(e^{\alpha t_{ij}})_{j\ne i}$ lies in this kernel. If the row
has $m_i$ distinct levels, these vectors have rank
$\min(m_i,n-d+1)$. Indeed a nonzero combination of $k$ distinct
real exponentials has at most $k-1$ distinct real zeros, by
dividing out the first exponential, differentiating and applying
Rolle's theorem inductively. Thus $m_i\le n-d$ and the vectors
span all vectors constant on these levels. Each shell indicator
belongs to the kernel, proving balance.

Only finitely many Gram matrices of balanced configurations occur
for fixed $n$, as observed by Ning \cite[pp.~4--5]{OddNing}.
For a level $t$, restrict its adjacency matrix $A$
and diagonal degree matrix $D$ to vertices incident with it.
Balance makes any nonzero coordinate column of these points
an eigenvector of $D^{-1}A$ with eigenvalue $t$. Only finitely
many graphs are possible, so the set of entries is finite.
If the conclusion failed, take positive lower cutoffs tending to
zero and upper cutoffs tending to infinity.
A subsequence of counterexamples would have one fixed Gram
matrix. Configurations with this Gram matrix are congruent, so
one fixed counterexample would minimize along both sequences,
contradicting Theorem~\ref{thm:gap}.
\end{proof}

\section{A fixed minimizer at large Gaussian parameters}
\label{sec:cold}

Simultaneous optimality along a sequence of Gaussian parameters
tending to infinity alone allows configurations strictly between
$2d$ and $3d$ points. The Petersen code gives such an example.
We first give a criterion that explains the role of infinitesimal
rigidity in this question.

For a tuple $X=(x_i)_{i=1}^n$ of unit vectors, write
$s(X)=\max_{i<j}x_i^\top x_j$, and let $D(X,Y)$ be the minimum
of $(\sum_i\|x_i-y_i\|^2)^{1/2}$ over congruent copies of $Y$,
allowing permutations. A contact of $X$ is a pair attaining $s(X)$.
Following the spherical rigidity convention of \cite[Section~2]{ColdRigidity},
call $X$ infinitesimally jammed if every family of vectors $v_i$
satisfying
\[
 x_i^\top v_i=0,\qquad
 x_i^\top v_j+x_j^\top v_i\le0\quad\text{on contacts}
\]
has the form $v_i=Lx_i$ for a common skew-symmetric matrix $L$.
Call $X$ balanced if for every $i$ and $t$ the shell sum
$\sum_{j\ne i:\,x_i^\top x_j=t}(x_j-tx_i)$ vanishes.
Use the unordered energy $F_f(X)=\sum_{i<j} f(x_i^\top x_j)$.

\begin{theorem}\label{thm:cold}
Suppose $X$ is the unique minimizer of $s$ up to congruence and is
infinitesimally jammed. The following are equivalent.
\begin{enumerate}
\item $X$ is balanced.
\item $X$ minimizes $F_{\exp(\alpha t)}$ for some sequence
$\alpha\to+\infty$.
\item For every sufficiently large $\alpha$, $X$ uniquely minimizes
$F_{\exp(\alpha t)}$ up to congruence.
\end{enumerate}
More generally, put $s=s(X)$. There exists a constant $c>0$ depending
only on $X$ such that $s(Y)-s\ge cD(X,Y)$ for every $Y$.
If $X$ is balanced and $f$ is differentiable, convex and nondecreasing
on $[-1,1)$, with $f'(s)>0$ and
\[
 f(s+u)\ge f(s)+f'(s)(u+\lambda u^2)
 \qquad(0\le u<1-s),\qquad \lambda\ge0,
\]
then for every configuration $Y$ of distinct points
\[
 F_f(Y)-F_f(X)\ge
 f'(s)\left(\lambda c^2-C_X\right)D(X,Y)^2,\qquad
 C_X=\tfrac12\max_i\sum_{j\ne i}(1+x_i^\top x_j).
\]
\end{theorem}

\begin{proof}
To prove the linear lower bound on $s(Y)-s$, suppose the ratio
to $D(X,Y)>0$ tends to zero along some sequence. By compactness
and uniqueness, $D(X,Y)\to0$. Align each $Y$ optimally and set
$w_i=y_i-x_i$. Pass to a subsequence on which $w_i/D(X,Y)\to v_i$.
Then $\sum_i\|v_i\|^2=1$ and $x_i^\top v_i=0$ by
$x_i^\top w_i=-\|w_i\|^2/2$. On each contact the first variation
is nonpositive by the choice of sequence. Optimal alignment gives
$\sum_i w_i^\top Lx_i=0$ for every skew-symmetric $L$, by varying
$X$ along $\exp(\tau L)X$. Hence $(v_i)$ is orthogonal to all
infinitesimal rotations, contradicting infinitesimal jamming.

Now assume balance. Write $t_{ij}=x_i^\top x_j$ and
$t'_{ij}=y_i^\top y_j$. After optimal alignment the sum of the
linear terms in the convexity inequalities is
\begin{align*}
 \sum_{i<j} f'(t_{ij})(t'_{ij}-t_{ij})
 &=\sum_{i<j}f'(t_{ij})\left[
 w_i^\top w_j-\frac{t_{ij}}2(\|w_i\|^2+\|w_j\|^2)\right]\\
 &\ge -C_X f'(s)D(X,Y)^2 .
\end{align*}
Here the equality uses balance on each shell and the last step uses
$0\le f'(t_{ij})\le f'(s)$. All convexity remainders are nonnegative.
For a pair attaining $s(Y)=s+u$ the tangent at $t_{ij}\le s$
is bounded at $s+u$ by the tangent at $s$. Thus this one remainder
is at least $\lambda f'(s)u^2$. This proves the displayed estimate.

For $f(t)=e^{\alpha t}$ we may take $\lambda=\alpha/2$.
In particular (1) implies (3), and (3) implies (2).
For (2) implies (1), stationarity in $x_i$ gives
\[
 0=\sum_t e^{\alpha t}\sum_{j\ne i:\,t_{ij}=t}(x_j-tx_i).
\]
Divide by the exponential of the largest occurring parameter
$\alpha t$, take the limit along the sequence, and repeat after
removing that shell. This yields balance.
\end{proof}

\begin{remark}
The same sufficient condition applies to $(1+t)^p$ and
$(2-2t)^{-p/2}$ for large $p$. For $p\ge2$ one may take
$\lambda=(p-1)/(2(1+s))$ and $\lambda=(p+2)/(4(1-s))$,
respectively, when $-1<s<1$. These follow by bounding $f''$
from below by $f''(s)$ to the right of $s$. For a centered
configuration $C_X=(n-2)/2$.
\end{remark}

\begin{corollary}\label{cor:cold-petersen}
The ten-point Petersen code on $S^3$ is the unique Gaussian
minimizer up to congruence for every sufficiently large positive
parameter $\alpha$. It is not a spherical $3$-design.
\end{corollary}

\begin{proof}
In $\mathbf 1^\perp\subset\mathbb R^5$ take
\[
 x_{ij}=\sqrt{5/6}\,(e_i+e_j-2\mathbf1/5),\qquad 1\le i<j\le5 .
\]
Distinct labels sharing an index have inner product $1/6$,
and disjoint labels have inner product $-2/3$.
Bachoc and Vallentin \cite[Theorem~1.1]{ColdBV} proved uniqueness
and optimality for the packing problem. The stabilizer of each
label in the coordinate permutation group has fixed space the
line through its vector in $\mathbf1^\perp$, so the code is balanced.

Let $X$ be the matrix with columns $x_{ij}$ and $V$ a tangent
velocity matrix satisfying the contact inequalities.
Write $B=X^\top V+V^\top X$. Its entries on contacts sum to zero
by balance, so each vanishes. Thus $B$ is supported on disjoint
pairs of labels. Fix four indices. Each of their three perfect
matchings $A$ gives a vector $u_A\in\mathbb R^{10}$ with ones
on its two edges and zeros elsewhere. The vector $Xu_A$ does
not depend on the matching. For distinct matchings $A,A'$,
$u_A^\top B u_{A'}=0$ since their edges meet. It follows that
\[
 0=(u_A-u_{A'})^\top B(u_A-u_{A'})
   =u_A^\top B u_A+u_{A'}^\top B u_{A'} .
\]
The three quantities have all pairwise sums zero, so each
vanishes. Each is twice the entry of $B$ between the two
edges of its matching. Varying the four indices proves $B=0$.
Since $X$ spans $\mathbf1^\perp$ by taking column differences,
$X^\top$ is injective on this space. Thus $B=0$ gives
$\ker X\subseteq\ker V$, so $V=LX$ and $L^\top=-L$ on
$\mathbf1^\perp$. Theorem~\ref{thm:cold} applies.

For each fixed point $x$, the sum $\sum_{y\in X}(x^\top y)^3$
is $1+6(1/6)^3+3(-2/3)^3=5/36$. This is incompatible with a
spherical $3$-design.
\end{proof}

For the Riesz family the much stronger full range of exponents
was determined by Cohn, G\'omez-Serrano, Kryvonos, Liehr and Taylor
\cite[Theorem~1.3]{PetersenEnergy}. In particular the Petersen code
uniquely minimizes the Riesz energy for every exponent greater than
two. The Gaussian conclusion above uses only packing uniqueness
and elementary first variations.

\section{The asymptotic gap above the cross polytope}
\label{sec:uo-density}

For each prime power $q$ put
\[
 D_q=q(q^2-q+1),\qquad N_q=(q+1)(q^3+1).
\]
The distinction between a bound in every sufficiently large
ambient dimension and attainment on a sequence of dimensions
is important here.

\begin{theorem}\label{thm:uo-density}
Uniformly over all $n$-point configurations in $S^{d-1}$
satisfying \eqref{eq:G} with $n>2d$,
\[
                  n\ge (1-o(1))d^{4/3}\qquad(d\to\infty).
\]
More explicitly, if $q\ge3$ is a prime power and $D_q\le d$,
with $d\le 3q^4/8$ required only for $q<6$, then
\begin{equation}\label{eq:uo-finite}
              n>\min\{(q+1)d,N_q\}.
\end{equation}
The leading constant is optimal. There are universally optimal
configurations with $d=D_q$, $n=N_q$ for every prime power $q$,
so the lower limit of $n/d^{4/3}$ over all such pairs with
$d\to\infty$ is one.
\end{theorem}

\subsection{The comparison configurations}
We recall the generalized quadrangle family of Cameron, Goethals
and Seidel \cite{OddCGS}, as identified in
\cite[Table~1 and the discussion of generalized quadrangles]{OddCK}.
We give the construction to specify exactly the dimensions,
cardinalities and signs of the inner products used in the comparison.

Take the totally isotropic two-dimensional subspaces of a
nondegenerate Hermitian space of dimension four over
$\mathbb F_{q^2}$ as the points of an incidence structure.
Its lines are the one-dimensional totally isotropic subspaces,
with incidence given by inclusion. The standard Hermitian form
has totally isotropic planes, by choosing vectors of norm zero in
two disjoint coordinate pairs. Every plane $W$ in our point set
satisfies $W=W^\perp$ and lies on $q^2+1$ lines. For each line $L$
the quotient $L^\perp/L$ is a nondegenerate Hermitian plane
and has $q+1$ isotropic one-spaces. Indeed, in orthonormal
coordinates their ratios have norm $-1$, and the norm map
$\mathbb F_{q^2}^*\to\mathbb F_q^*$ is onto with kernel of order
$q+1$. This also gives the normalization of the diagonal entries
in an orthogonal basis. Such a basis exists also in
characteristic two. Indeed, if all diagonal values vanished,
evaluation on $u+\alpha v$ for all $\alpha$ would force the
pairing of $u,v$ to vanish by nondegeneracy of the field trace
pairing. One can thus split off a nonsingular vector and continue
in its orthogonal complement. Thus a line contains $q+1$ points.
If $L$ is not incident with $W$, then $L^\perp\cap W$ has
dimension one, and its span with $L$ is the unique point on $L$
collinear with $W$. This gives a generalized quadrangle of order
$(q,q^2)$, also in even characteristic.

Let $A$ be the adjacency matrix for collinearity of distinct
points. Each point has $k=q(q^2+1)$ neighbors. Two adjacent points
have exactly $q-1$ common neighbors, the other points of their
line. Two nonadjacent points have $q^2+1$, one on each line through
the first point. Counting paths of length two from a fixed point
to its nonneighbors now gives $1+k+k(k-q)/(q^2+1)=N_q$ points.
On the orthogonal complement of the constants, the common-neighbor
counts give $(A-(q-1)I)(A+(q^2+1)I)=0$. Taking traces gives
multiplicity $D_q$ for $-(q^2+1)$. Consequently
\[
 G=(1-q^{-2})I+q^{-2}J-(q+1)q^{-2}A
\]
is $N_q/D_q=(q+1)^2/q$ times the projection onto that eigenspace,
where $J$ is the all-ones matrix. It is the Gram matrix of a
centered unit norm tight frame, with off-diagonal entries
$-1/q$ and $1/q^2$. Each row has cube sum
$1-k/q^3+(N_q-1-k)/q^6=0$. Hence the sum of the third tensor
powers has squared norm zero. This two-distance $3$-design is
universally optimal by \cite[Theorem~1.2]{OddCK}.

\subsection{The lower bound}
\begin{proof}[Proof of Theorem~\ref{thm:uo-density}]
Assume $n\le N_q$. Taking any $n$ points of the preceding code and
embedding in dimension $d$ gives $s\le q^{-2}$ for the largest
inner product of the configuration in \eqref{eq:G}, since it minimizes the
largest inner product. By Theorems~\ref{thm:odduniversal}
and~\ref{thm:gap} it is a balanced spherical $3$-design
and $\mu=n/d\ge16/5$. For each point the off-diagonal inner products
$t$ satisfy
\begin{equation}\label{eq:uo-row}
 \sum t=-1,\qquad \sum t^2=\mu-1,\qquad \sum t^3=-1.
\end{equation}
In particular $s>0$, since otherwise $\sum t^2\le -\sum t$.
One antipodal pair would imply
$\mu-2\le(n-2)s^2$ by either of its rows.
For $q\ge6$ the right side is at most
$(N_q-2)/q^4<6/5$, which is impossible. For smaller $q$ it is
strictly less than $\mu d/q^4\le3\mu/8$, also impossible.

Let $-a$ be the smallest off-diagonal inner product. In a row
containing it, $\sum(t+a)t^2=a(\mu-1)-1>0$, since that row has
a positive entry. In particular $a>1/(\mu-1)$. Suppose $\mu\le q+1$.
Balance gives at least two neighbors at $-a$, so
Lemma~\ref{lem:projected} with upper bound $q^{-2}$ gives
\[
 2s<1/q<a\le \frac{\mu}{q^2-1}-\frac1{q^2}
              \le\frac1{q-1}-\frac1{q^2}<1/2.
\]
By monotonicity of $a(1-a)$ on this interval and
Lemma~\ref{lem:mixcubic},
\[
 \frac{q-1}{q^2}<a(1-a)\le s(\mu-2)\le\frac{q-1}{q^2},
\]
a contradiction. This proves \eqref{eq:uo-finite}.

For arbitrary large $d$ choose the largest prime $q\le d^{1/3}$.
The prime number theorem gives $q\sim d^{1/3}$, so both dimension
conditions hold and both arguments of the minimum in
\eqref{eq:uo-finite} are asymptotic to $d^{4/3}$. Finally
$N_q/D_q^{4/3}\to1$, proving sharpness.
\end{proof}

\subsection{The shape of asymptotically extremal configurations}
\label{sec:uo-concentration}
The comparison by deletion alone does not cover all sequences
$n\sim d^{4/3}$. In particular, the largest available quadrangle
in dimension at most $d$ may have fewer than $n$ points.
For the next result we instead project a slightly larger
quadrangle and compare an exponential energy whose parameter
grows with $d$. This step uses a specified intermediate Gaussian
and is not asserted under \eqref{eq:G} alone.

\begin{theorem}\label{thm:uo-concentration}
Suppose $X$ minimizes every Gaussian energy along a sequence with
$d\to\infty$ and $n\sim d^{4/3}$. Write $R=d^{1/3}$,
$t_{ij}=x_i^\top x_j$ and $\mu=n/d$. For every $\varepsilon>0$,
\begin{equation}\label{eq:uo-concentration}
 \frac1{n(\mu-1)}
 \sum_{\substack{i\ne j\\ |Rt_{ij}+1|>\varepsilon}}
 t_{ij}^2(1+R|t_{ij}|)\longrightarrow0 .
\end{equation}
Consequently, for some $\varepsilon_d\to0$, in all but $o(n)$
rows there are $(1+o(1))d$ off-diagonal entries satisfying
$|Rt_{ij}+1|\le\varepsilon_d$. Together they account for
$1-o(1)$ of the off-diagonal square sum in that row.
\end{theorem}

We include the projection estimate used below.
\begin{lemma}\label{lem:uo-projection}
Let $D\ge d\to\infty$ and $1\le q=o(d)$.
There is a random map from any finite configuration of unit vectors
in $\mathbb R^D$ to unit vectors in $\mathbb R^d$ such that each
pair with inner product $t$ has new inner product $T$ satisfying
\[
       \mathbb E e^{qT}\le
        e^{qt}\exp\left(O\left(q^2\left(\frac1d-\frac1D\right)\right)\right).
\]
\end{lemma}
\begin{proof}
At each step from dimension $m$ to $m-1$, project orthogonally
away from $z=(\pm1,\ldots,\pm1)/\sqrt m$ with independent uniform
signs in an orthonormal basis, and normalize. A zero projection
may be replaced by any unit vector in $z^\perp$. For two unit
vectors $x,y$ put $u=z^\top x$, $v=z^\top y$, $L=u^2+v^2$.
Then
\[
 \mathbb E e^{bu}\le e^{b^2/(2m)},\qquad
 \Pr(L>r)\le4e^{-mr/4}
\]
by $\cosh a\le e^{a^2/2}$ and the exponential Markov bound.
On $L\le1/2$ the change in inner product is
\[
 \Delta=\frac{t-uv}{\sqrt{(1-u^2)(1-v^2)}}-t
       = t L/2-uv+O(L^2).
\]
The displayed linear combination of quadratic terms has mean
zero by isotropy. Hence $\mathbb E e^{q\Delta}=1+O(q^2/m^2)$
uniformly in $t\in[-1,1]$. Indeed the Taylor remainder after
$1+q(t L/2-uv)$ on the good event is $O(q^2 L^2 e^{CqL})$
for an absolute constant $C$, and the tail estimate gives
$\mathbb E L^2 e^{CqL}=O(m^{-2})$ by integration. The exceptional
event contributes $O(e^{2q-m/8})$ since $|\Delta|\le2$.
Iterating conditionally gives the claim as
$\sum_{m=d+1}^D m^{-2}\le 1/d-1/D$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:uo-concentration}]
Take the smallest prime $q\ge\max\{R+1,n^{1/4}\}$, so that
$q\sim R$, $D=D_q\ge d$, $D-d=o(D)$ and $N_q\ge n$.
Select a uniform $n$-subset of the quadrangle code and apply
Lemma~\ref{lem:uo-projection}. The exponential factor is
$1+o(1/q)$, since $d\sim q^3$. Repeated images are harmless by
continuity of the energy. Write $\langle\cdot\rangle$ for the
uniform average over ordered distinct pairs of $X$. Comparing
the completely monotonic potential
$e^{qt}=e^q e^{-q\|x-y\|^2/2}$ with the mean candidate energy gives
\[
 \langle e^{qt}\rangle
 \le \frac{k}{N_q-1}e^{-1}
    +\left(1-\frac{k}{N_q-1}\right)e^{1/q}+o(1/q)
 =1+\frac{e^{-1}+o(1)}q,
 \qquad k=q(q^2+1).
\]
Here an ordered pair sampled uniformly from the subset is
uniform on ordered distinct pairs of the full code.

Put $Y=qt$ and give pairs density $Y^2/\langle Y^2\rangle$
relative to the uniform measure, defining a probability measure
$\nu$. By \eqref{eq:uo-row},
\[
 \langle Y\rangle=-q/(n-1)=o(1/q),\qquad
 \langle Y^2\rangle=q^2(\mu-1)/(n-1)\sim1/q,\qquad
 \mathbb E_\nu Y=-q/(\mu-1)\to-1.
\]
The function $\phi(y)=\int_0^1(1-v)e^{vy}\,dv$ is strictly convex
and $e^y=1+y+y^2\phi(y)$. The energy bound implies
$\mathbb E_\nu\phi(Y)\le e^{-1}+o(1)=\phi(-1)+o(1)$.
Thus the nonnegative gap above the tangent at $-1$ has expectation
$o(1)$. For any fixed $\varepsilon>0$ the gap is at least
$c_\varepsilon(1+|y|)$ on $|y+1|\ge\varepsilon$, by strict
positivity at $-1\pm\varepsilon$ and convexity along each ray.
Since $q/R\to1$ this proves \eqref{eq:uo-concentration}.
Taking a sufficiently slowly vanishing tolerance and using
Markov's inequality gives the row assertion, because each
selected square is $(1+o(1))/R^2$ and the off-diagonal square
sum in every row is $\mu-1\sim R$.
\end{proof}

\begin{corollary}\label{cor:uo-two-level}
Under the hypotheses of Theorem~\ref{thm:uo-concentration},
the largest off-diagonal inner product satisfies
$s\ge(1-o(1))R^{-2}$. If also $s\le(1+o(1))R^{-2}$,
then the row conclusion holds uniformly in every row and in
each row all but $o(n)$ entries are $(1+o(1))R^{-2}$. The
additional upper bound holds, for instance, if along the sequence
there are prime powers $q\sim R$ with $D_q\le d$ and $n\le N_q$.
\end{corollary}
\begin{proof}
In a row furnished by Theorem~\ref{thm:uo-concentration},
the indicated negative entries have absolute sum
$(1+o(1))d/R\sim R^2$. Hence $(n-1)s\ge(1-o(1))R^2$ by the
centroid identity. With the additional upper bound, an antipodal
pair is impossible since $(n-2)s^2=O(1)$ while $\mu-2\to\infty$.
For the least inner product $-a$, use the cube sum for the
lower bound and balance with Lemma~\ref{lem:projected} for the
upper bound:
\[
  1/(\mu-1)<a\le s\mu/(1-s)-s.
\]
Thus $Ra\to1$.
In every row $\sum(t+a)t^2=a(\mu-1)-1=o(1)$ with nonnegative
summands. Thus for each fixed $\varepsilon>0$ the square sum
over $Rt\ge-1+\varepsilon$ is $o(R)$, uniformly in the row.
This proves the uniform count with a sufficiently slowly vanishing
tolerance. Omitting the selected negative entries in each row,
the remaining entries sum to $(1+o(1))R^2$ and number
$(1+o(1))n$. Their total deficit from $s$ is $o(R^2)$, proving
the claim by Markov's inequality. The last assertion follows by
comparison with a subset of the quadrangle code.
\end{proof}

\subsection{A second-order obstruction near a quadrangle dimension}
\label{sec:uo-trace}
A trace estimate improves the elementary bound in
\eqref{eq:uo-finite} when $d$ is close to $D_q$.
The proof uses both a nonnegative matrix
of deficits and its entrywise square.

\begin{proposition}\label{prop:uo-trace}
Let $q$ tend to infinity through prime powers. Suppose a configuration
satisfying \eqref{eq:G} has $D_q\le d$, $2d<n\le N_q$. Then
\[
 4\frac{d-D_q}{q^2}+3\frac{N_q-n}{d}\le1+O(q^{-1}).
\]
In particular, at $d=D_q$ every set satisfying \eqref{eq:G} with $n>2d$
satisfies $n/d\ge q+5/3-O(q^{-1})$.
\end{proposition}
\begin{proof}
Take $q\ge6$. The comparison code
gives the upper bound $s=q^{-2}$ on the inner products.
By \eqref{eq:uo-finite} we have
$q+1<\mu=n/d\le N_q/D_q=q+2+1/q$, so
\[
 L=(d-D_q)/q^2=O(1),\qquad H=(N_q-n)/d=O(1),\qquad
 \mu=q+2-L-H+O(q^{-1}).
\]
There are no antipodal pairs by the same argument as in
Theorem~\ref{thm:uo-density}. If $-a$ is the least inner product,
the row cube sum, balance and Lemma~\ref{lem:projected} give
$1/(\mu-1)<a\le s\mu/(1-s)-s$, hence
$a=q^{-1}+O(q^{-2})$.

Write $G$ for the Gram matrix. Introduce the entrywise
nonnegative matrices
\[
 B=sJ+(1-s)I-G,\qquad E=B\circ B,\qquad F=(a+s)B-E,
\]
where $\circ$ denotes entrywise multiplication. The three
orthogonal spaces of constants, the image of $G$, and their
joint orthogonal complement reduce all three matrices.
Indeed $G^2=\mu G$, $GJ=0$, and the third moment gives
$(G\circ G)G=0$. The eigenvalues of $B$ on these three spaces
are $m=1+(n-1)s$, $-(\mu-1+s)$, and $1-s$, respectively.
Expanding $E$ gives
\[
 E=s^2J-2sG+G\circ G-(1-s)^2 I.
\]
On the first two spaces it acts by
\begin{align*}
 M&=\mu-1+2s+(n-1)s^2=q+2-L-H+O(q^{-1}),\\
 -\gamma&=-((1-s)^2+2s\mu)=-1-2/q+O(q^{-2}).
\end{align*}
Correspondingly $F$ acts by
$(a+s)m-M=O(1)$ and
$\gamma-(a+s)(\mu-1+s)=O(q^{-1})$.
In particular $F$ has bounded row sum and entries
$0\le F_{ij}\le(a+s)^2/4=O(q^{-2})$, so
$\operatorname{tr} F^2=O(q^2)$.

On the remaining space let $f_j$ be the eigenvalues of $F$.
Since $\operatorname{tr}F^3\ge0$ by entrywise nonnegativity,
$\sum_j f_j^3\ge-O(1)$. The eigenvalues of $E$ there are
$b-f_j$, where $b=(a+s)(1-s)=O(q^{-1})$. Hence
\[
 \sum_j(b-f_j)^3
 \le O(1)+3b\sum_j f_j^2+3b^2\sqrt{n\sum_j f_j^2}+nb^3
 =O(q).
\]
Using entrywise nonnegativity again yields
\[
 0\le\operatorname{tr}E^3\le M^3-d\gamma^3+O(q)
   =(1-4L-3H)q^2+O(q).
\]
This proves the claim.
\end{proof}

\section{One fixed potential and a large parameter sequence}
\label{sec:rieszgap}

The asymptotic gap needs only a single additional test at a fixed
potential. We state this for a function $f$ of inner product, with
ordered energy $\sum_{i\ne j} f(x_i^\T x_j)$.

\begin{theorem}\label{thm:rieszgap}
Fix $f:[-1,1)\to\R$ with $c_0=f(0)$ and
\[
 f(t)=c_0+c_1t+c_2t^2+c_3t^3+o(|t|^3)\quad(t\to0),
 \qquad c_3>0.
\]
Suppose $X\subset S^{d-1}$ has $n>2d$ points, minimizes the energy
for $f$ and also minimizes the energy for one of the families
\[
                   (1-t)^{-a},\qquad e^{at}
\]
along some sequence $a\to\infty$. Then, uniformly as $d\to\infty$,
\[
                         n\ge(1-o(1))d^{4/3}.
\]
\end{theorem}

The same set must work for all tests in a given dimension.
The large parameters may depend on the set. The fixed test may
be $t^3$, $-\log(1-t)$, or either family at any fixed $a>0$.
There is no condition on $f$ away from a neighborhood of zero.
In particular the conclusion holds for a common minimizer of
Riesz energies along two sequences of positive exponents tending
to zero and infinity. Up to a positive factor, $(1-t)^{-a}$ is the
Euclidean Riesz kernel of exponent $2a$. Subtracting one and
dividing by $a$ gives $-\log(1-t)$ as $a\downarrow0$, and one
can pass to the limit against each fixed competitor. All comparisons
use distinct points. For these examples the leading constant is
best possible by the universally optimal generalized quadrangle
family of Section~\ref{sec:uo-density}. For $t^3$ this follows
directly from the vanishing third tensor sum.

\begin{proof}
Suppose that $2d<n\le(1-\eps)d^{4/3}$ along a sequence for
some $\eps>0$. Write $t_{ij}=x_i^\T x_j$, $\mu=n/d$ and
$s=\max_{i\ne j}t_{ij}$. The large parameter comparison forces
$s$ to be optimal by taking $a$-th roots of the energy. Thus
\begin{equation}\label{eq:rieszs}
 0<s\le (1+o(1))d^{-2/3}.
\end{equation}
Indeed the lower bound follows from the orthoplex bound. For the
upper bound take the largest prime $q\le d^{1/3}$ and use $n$
points of the generalized quadrangle code of
Section~\ref{sec:uo-density}. Its dimension $D_q=q(q^2-q+1)$
is at most $d$, its size $N_q=(q+1)(q^3+1)$ exceeds $n$
eventually, and $q\sim d^{1/3}$.

\smallskip\noindent\emph{The large parameter conditions.}
As in the inverse power argument of \cite[p.~3]{GaussCEKS},
at each point divide the tangential first variation by the
derivative of the kernel at the highest remaining inner product
and let $a\to\infty$. Successive removal of the shells proves
balance. Hence $\sum_i x_i$ is parallel to every point and must
vanish. Also each point is an eigenvector of
$M=\sum_i x_ix_i^\T$.
At an endpoint of an edge of product $s$ the projections of its
$s$-neighbors span the tangent space. Otherwise move that point
along a great circle in a tangent direction orthogonal to these
projections. After division by the derivative at $s$, the
second variation contributes $-s$ per incident contact, while
all smaller products contribute $o(1)$. Indeed for either family
the ratios of the first and second derivatives at any fixed lower
level to the first derivative at $s$ decay exponentially up to
a polynomial factor. This contradicts minimality. The endpoint
and its neighbors have the same eigenvalue of $M$, since $s>0$.
They span $\R^d$, so $M=\mu I$.

\smallskip\noindent\emph{The antipodal case.}
An antipodal pair implies $\mu-2\le(n-2)s^2$, hence $\mu=2+o(1)$
by \eqref{eq:rieszs}. If the whole set is antipodal, the motion
of Section~\ref{sec:evenuniversal} gives a short contradiction
in this range. With $m'=n/2=d+r$ axes we have $1\le r=o(d)$
and $ds\ge\sqrt{rd/(m'-1)}$ by the row square sum. The contact graph
on its $l$ active axes has minimum degree at least $d$ by
spanning and balance, so $l\sim d$ and its complement $B$ has
maximum degree at most $r-1$. In the formal matrix space of
that section $D\sim d^2/2$ and the admissible subspace has
codimension $R\le lr+d=O(dr)$. All moving contacts have zero
first derivative. Dividing the second variation by the kernel
derivative at $s$ therefore gives the first inequality of
\eqref{eq:motionlower}. Since $T\one=0$, this yields
\[
             -\tr(TBT^\T)\ge(1+sd)\fn T^2 .
\]
The matrix $K$ of the left form on the formal space has trace
zero, since each basis vector has at most one entry in a given
row and $B$ has zero diagonal. By compression from the unrestricted
matrix space, $\fn K^2\le m'\fn B^2=O(d^2r)$. For the projector
$P$ onto the admissible subspace we get
\[
  1+sd\le\frac{|\tr((I-P)K)|}{D-R}
  \le\frac{\sqrt R\fn K}{D-R}=O(r/\sqrt d)=o(\sqrt r),
\]
a contradiction.

\smallskip\noindent\emph{Comparison functional.}
Write $R(t)=f(t)-\sum_{j=0}^3c_jt^j$. Up to an additive constant,
the ordered energy of $Z=\{z_i\}$ is
\[
 \mathcal D(Z)=c_1\Big\|\sum_i z_i\Big\|^2
  +c_2\Big\|\sum_i z_i z_i^\T-\mu I\Big\|_{\mathrm F}^2
  +c_3\Big\|\sum_i z_i^{\otimes3}\Big\|^2
  +\sum_{i\ne j}R(z_i^\T z_j).
\]
Thus $R(t)=o(|t|^3)$ at zero.
Put $\Gamma_i=\sum_j t_{ij}^3$ and
$\Gamma=\sum_i\Gamma_i=\|\sum_i x_i^{\otimes3}\|^2$.
The absolute sum of the negative products in any row is at most
$1+(n-1)s$ by centering. Hence the Gram identity $G^2=\mu G$
gives for $i\ne j$
\begin{equation}\label{eq:rieszentry}
  (\mu-2)t_{ij}=\sum_{l\ne i,j}t_{il}t_{lj}
                        \ge -2s(1+(n-1)s).
\end{equation}
We consider two regimes after passing to a subsequence.

\smallskip\noindent\emph{Growing density.}
Suppose $\mu\to\infty$. The negative products have magnitude
$O(s/\mu+ds^2)=o(1)$ by \eqref{eq:rieszentry}. Put
$P_i=\sum_{j\ne i:t_{ij}>0}t_{ij}^3\le s(\mu-1)=o(1)$.
Since $\sum_{i\ne j}|t_{ij}|^3=n-\Gamma+2\sum_i P_i=O(n)$,
the local bound gives $\mathcal D(X)=c_3\Gamma+o(n)$.

Choose a power of two $p\asymp\mu^{1/3}$.
One layer consists of $\lfloor d/D_p\rfloor$ orthogonal copies of
the $p$-quadrangle code. It spans dimension $d_0>d-D_p$, has
size $n_0=\nu d_0$ for $\nu=N_p/D_p\asymp p$, and has vanishing
centroid and third tensor sum. Its frame operator is $\nu$ times
the projector onto its span. The distinct products have magnitude
at most $1/p$. By the row square sums the sum of the off-diagonal
absolute cubes is at most $n_0(\nu-1)/p=O(n_0)$, so its total
remainder is $o(n_0)$.

Use $b=\lfloor n/n_0\rfloor$ independently and uniformly rotated
layers and $h=n-bn_0=O(pd)=o(n)$ independent uniform points.
All points are distinct almost surely. The expected squared
centroid and third tensor norms are each $h$. The centered frame
operators of the independent pieces have mean zero, so the expected
squared frame error is at most
\[
 b\nu^2d_0(1-d_0/d)+h=O(\mu p^4+h)=o(n),
\]
since $p^4=o(d)$. For points from different pieces the dot product $T$ has the
law of a coordinate of a uniform point. Its fourth and eighth
moments are $3/(d(d+2))$ and $105/(d(d+2)(d+4)(d+6))$.
Thus the expected sum of absolute cubes between pieces is
$O(n^2/d^{3/2})=o(n)$ by H\"older's inequality, and the expected
sum of eighth powers is $O(n^2/d^4)=o(1)$. By Markov's inequality
we may simultaneously make all three squared norms and the sum
of absolute cubes between pieces $o(n)$ while keeping the largest
absolute product between pieces $o(1)$. This gives a competitor
with $\mathcal D=o(n)$, regardless of the behavior of $f$ near
one. Hence $\Gamma=o(n)$.

By balance $\sum_x(u^\T x)^2x=\Gamma_i u$ at $u=x_i$.
For $u=x_i,v=x_j$ with $t_{ij}=-c<0$ write $z=u^\T x,w=v^\T x$.
Summing $z^2w+zw^2\le s(z^2+w^2)$ over $x\ne u,v$ yields
\[
       c(1-c)\le s(\mu-1-c^2)+c(\Gamma_i+\Gamma_j)/2 .
\]
The negative absolute cubes in row $i$ sum to $1-\Gamma_i+P_i$.
Multiplying by $c^2$ and summing over ordered negative pairs gives
\begin{align}
 n-o(n)\le\sum_{t_{ij}<0}|t_{ij}|^3(1-|t_{ij}|)
 &\le ns(\mu-1)^2+\sum_i\Gamma_i(1-\Gamma_i+P_i)\notag\\
 &\le ns(\mu-1)^2+o(n).
 \label{eq:rieszmix}
\end{align}
Indeed $\Gamma_i P_i\le(1+P_i)P_i$ even for negative $\Gamma_i$.
Thus $1-o(1)\le s(\mu-1)^2$, contradicting \eqref{eq:rieszs}
and $n\le(1-\eps)d^{4/3}$.

\smallskip\noindent\emph{Bounded density.}
Let $Y$ be the $m>0$ unpaired points of $X$.
If $-c\in(-1,0)$ occurs, balance gives distinct $x_j,x_k$
with product $-c$ against one point. Retain their common
contribution $c^2$ in \eqref{eq:rieszentry}. Then
\[
 c^2\le(\mu-2)s+2s(1+(n-1)s)=o(1).
\]
Every unpaired row thus has $\Gamma_i=1+o(1)$ by its bounded
square sum, and its off-diagonal remainders sum to $o(1)$.
In a paired row all entries except the self and antipodal entries
have magnitude at most $s$, with square sum $\mu-2\le ns^2$.
The total remainder on these small entries in all paired rows
is $o(n^2s^3)=o(1)$. The cube sums of opposite rows cancel. Hence
\begin{equation}\label{eq:localpaired}
 \mathcal D(X)=(c_3+o(1))m+(n-m)R(-1)+o(1).
\end{equation}

We give a comparison with prescribed products inside disjoint
pairs. Put $M=\lfloor n/2\rfloor\ge d$. Choose $d_++d_-=d$
with $d_+$ even, $d_+=0$ or $d_+\asymp d$, and $d_-\asymp d$.
In the two dimensions $d_\pm$ choose unit norm tight frames
$(u_i)_{i=1}^M$ and $(v_i)_{i=1}^M$ respectively, the first
centered, both with off-diagonal products $O(\sqrt{\log d/d})$.
Omit the first frame if $d_+=0$.

For a frame of dimension $D<M$ select $\lfloor D/2\rfloor$
sine--cosine pairs from the real orthonormal Fourier basis of
order $M$, adding the constant row for odd $D$. Scale the rows
by $\sqrt{M/D}$. The columns are unit vectors and the frame
operator is scalar. For different columns the selected pairs
contribute $2/D$ times a sum of cosines. The sum over all
frequencies $1,\ldots,\lfloor(M-1)/2\rfloor$ has absolute value
at most one by summing the roots of unity. Uniform sampling without
replacement gives a deviation $O(\sqrt{D\log d})$ simultaneously
for all pairs with positive probability by Hoeffding's inequality
\cite[Theorem~4]{GaussHoeffding}
and a union bound. When $D=M$ only the second frame is needed
and an orthonormal basis suffices.

Use the $M$ pairs
\[
           \left(\sqrt{d_+/d}\,u_i,\ \pm\sqrt{d_-/d}\,v_i\right).
\]
These are centered with frame operator $(2M/d)I$. If $n$ is
odd add a unit vector in the second space with all products
$O(d^{-1/2})$, using a coordinate direction for the Fourier
frame or a flat vector for a basis. All points are distinct for
large $d$. The squared centroid and frame error are $O(1)$.
The paired products equal $b=2d_+/d-1$, and all other
off-diagonal absolute cubes sum to $O(\sqrt{d\log d})$ by the
maximum bound and the bounded operator norm of the frame.
The competitor therefore has
\[
 \mathcal D=c_3n+2M(c_3b^3+R(b))+O(\sqrt{d\log d}).
\]

If $R(-1)\ge c_3$, fix a sufficiently small $\eta>0$ and take
$d_+$ even nearest to $(1-\eta)d/2$. Then $b\to-\eta$ and
$|R(b)|\le c_3|b|^3/2$ by the local expansion. The comparison
saves a fixed positive fraction of $n$ over $c_3n$, contradicting
\eqref{eq:localpaired}. Otherwise take $d_+=0$, so $b=-1$.
The upper bound $nR(-1)+O(\sqrt{d\log d})$ now implies
$m=O(\sqrt{d\log d})$.

In an unpaired row the products with paired points have squared
sum at most $ns^2=o(1)$. Within $Y$ the off-diagonal sum
is $-1$ by centering, and the positive mass is at most $ms=o(1)$.
The negative mass is therefore $1+o(1)$, giving a total
off-diagonal square sum $o(1)$, contrary to $\mu-1>1$.
\end{proof}

\section*{Verification and disclosure}

The small comparison codes in Section~\ref{sec:oddcompetitors}
can be checked with integer arithmetic. The supplement includes
the seeds and an exact check of every pair. It also checks the
final polynomial inequalities for the second variation.
The accompanying Lean~4 supplement proves the cardinality gap,
the equality classification and the asymptotic cardinality bound.
Its entry point is \texttt{Kerdock.Universal.paper\_results}.
The implication from the two Gaussian sequences to the three
design moments in that statement is for $d\ge3$ and $n>2d$.
The concentration statement there assumes optimality at every
positive Gaussian parameter. See \texttt{CLAIMS.md} for the range
of the formal results and the separate finite computations.

OpenAI Codex generated the mathematical arguments, formal proofs,
computations and text under the author's direction. The author
takes responsibility for the claims. The paper has not undergone
external peer review.

\end{document}